\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Prob}{\mathbb P}
\newcommand{\JR}{\mathcal J}
\newcommand{\Om}{\Omega}
\newcommand{\lgt}{\log_{2}}
\DeclareMathOperator{\lc}{lc}
\allowdisplaybreaks[1]
\date{}
\title[Arithmetic pullbacks on the punctured plane]{Arithmetic pullbacks on the punctured plane\\ and divisor counts along translates}
\hypersetup{pdftitle={Arithmetic pullbacks on the punctured plane and divisor counts along translates},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the sixteenth paper in the series \emph{Complex Geometry of Integers}.}

\begin{document}
\begin{abstract}
We construct monic irreducible integer polynomials with prescribed affine
jets at finitely many integers. For each degree exceeding the total
interpolation multiplicity, all sufficiently large integer parameters
in an explicit family work. On the plane punctured at the integers
every relative path class can be realized between prescribed unramified
preimages. We then compare the divisor counts at the images of integer
translates with those at the translates themselves. For fixed positive step and admissible shifts, every fixed finite
family of such maps with unit slope at the marked origin has simultaneous
absolute differences exceeding
$(\log X)^{\log 2-\eps}$ for a proportion tending to one of the first
$X$ indices. For a triangular differential system this separates the
local monodromy spectra. For families
with the same interpolation conditions we compute joint comparison
densities. For two nonproportional polynomials irreducible over $\Q$,
the absolute divisor gap exceeds $(\log X)^{\log 2}$ with limiting
probability $3/4$. A joint limit for signed
sums gives the corresponding laws for logarithmic spectral gaps.
\end{abstract}
\maketitle

\section{Introduction}

Put $\Om=\C\setminus\Z$. A polynomial $g$ gives a holomorphic map
$g^{-1}(\Om)\to\Om$. We study the extent to which one can prescribe its
behaviour over finitely many punctures while retaining control of paths
between chosen sheets. We then ask whether a fixed choice of polynomials
can preserve the arithmetic data at almost all subsequent translates.

For a real algebraic integer $\alpha$ of degree $k$ put
\[
 g_\alpha(T)=\prod_{\sigma:\Q(\alpha)\hookrightarrow\C}
                 (T+\sigma(\alpha)),\qquad
 f_\alpha(z)=g_\alpha(z-\alpha).
\]
Thus $g_\alpha(T)$ is the norm of $T+\alpha$, and $g_\alpha$ is the
monic minimal polynomial of $-\alpha$. Translation of the source
identifies the maps $g_\alpha$ and $f_\alpha$. In particular the marked
source points $t_i$ in the $T$-coordinate correspond to $\alpha+t_i$.

\begin{theorem}\label{th:paths}
Let $t_1,\ldots,t_b$ be distinct integers, $\ell_i\ge2$, and put
\[
 P(T)=\prod_{i=1}^b(T-t_i)^{\ell_i},\qquad L=\sum_{i=1}^b\ell_i .
\]
Let $m,H$ be integers with $H>0$ and $m+Ht_i\ne0$ for all $i$.
For each integer $k>L$ set
\begin{equation}\label{eq:family}
 W(T)=(T-t_1)^{k-1-L}P(T),\qquad
 g_A(T)=m+HT+(T+A)W(T).
\end{equation}
For every sufficiently large positive integer $A$ the following hold.
\begin{enumerate}
\item $g_A=g_\alpha$ for a real algebraic integer $\alpha=A+O(1)$
of degree $k$, and
$g_A(t_i+u)=m+Ht_i+Hu+O(u^{\ell_i})$.
\item For any two points of $\Om$ and any prescribed unramified
preimages of them, each path class relative to the endpoints is the
image of a path class between these preimages. In particular the
induced homomorphism on fundamental groups is onto.
\end{enumerate}
Consequently one may also prescribe based meridians at all the marked
integers $m+Ht_i$, using their specific preimages $t_i$.
\end{theorem}

Here and below realizing a class permits a change of its representative by
a homotopy fixing the endpoints. This qualification is essential even for
a quadratic map. For $g(z)=z^2+1/2$ the constant path at $3/2$ cannot
itself lift from $1$ to $-1$. Its class in $\Om$ contains a loop about
$1/2$ with such a lift.

Write $\tau$ for the positive divisor function and
$\beta(N)=\tau(N)-2$ for integers $N\ge2$. This counts ordered
factorizations into two integers greater than one. Let $\log$ denote
the natural logarithm.

\begin{theorem}\label{th:density}
Fix positive integers $M,m$ with $m>1$ and a finite set $\JR\subset\Z$
such that $m+j>1$ for $j\in\JR$. Let $g_1,\ldots,g_s$ be nonconstant
integer polynomials with positive leading coefficients, $g_i(0)=m$
and $g_i(T)\ne m+T$. For $t=Mn$ put
\[
 Q_j=m+t+j,\qquad P_{ij}=g_i(t)+j,\qquad
 \widetilde P_{ij}=g_i(t+j).
\]
For each $\eps>0$, a proportion tending to one of the integers
$1\le n\le X$ satisfy simultaneously
\begin{equation}\label{eq:diff}
 |\beta(B)-\beta(Q_j)|>(\log X)^{\log 2-\eps}
 \qquad
 (1\le i\le s,\ j\in\JR,\ B\in\{P_{ij},\widetilde P_{ij}\}).
\end{equation}
All arguments of $\beta$ are at least two for sufficiently large $n$.
\end{theorem}

In particular, take $H=1$ and include $0$ among the nodes in
Theorem~\ref{th:paths}. Every finite collection of the resulting maps
satisfies Theorem~\ref{th:density}. Even a choice among these maps
depending on $n$ must obey the same lower bound outside a set of
relative size $o(1)$. In Section~\ref{sec:orders} we choose maps with
the same prescribed jets and compute densities for the directions of
the inequalities. The two orders of applying a shift and a polynomial
matter in those computations.
Theorem~\ref{th:critical} identifies the fluctuations at the critical
exponent. Corollary~\ref{cor:simultaneous} shows how a shared reference
value affects the probability that all comparisons exceed a given
threshold.

\subsection*{Background}
Finiteness of reducible specializations in Hilbert's irreducibility
theorem is a separate condition on a family, studied for example by
M\"uller \cite{Muller}. For the particular pencils used here an elementary
bounded-factor argument applies to both a polynomial and the moving
part of its derivative. Controlling the critical values then permits
the prescription of sheets.

The probabilistic input concerns the joint fluctuations of the numbers
of prime divisors of polynomial values. The one-variable coprime case
goes back to Tanaka \cite{Tanaka}. El-Baz, Loughran and Sofos
\cite[Corollary~1.9]{ELS} give a more general theorem in which common
irreducible factors determine the correlations. We include the argument
for positive indices and show how multiplicities of factors enter
the logarithms of the divisor counts. The application to spectra uses
only the diagonal entries of a logarithmic triangular system.

\section{Integer interpolation and critical values}

\begin{lemma}\label{lem:pencil}
Suppose $U,V\in\Q[T]$ are coprime, of degrees $d$ and $d-1$,
respectively, with $d\ge2$. For all sufficiently large positive integers
$A$ the polynomial $U+AV$ is irreducible over $\Q$. It has $d-1$
bounded roots counted with multiplicity and the remaining root is real,
of the form $-A\lc(V)/\lc(U)+O(1)$.
\end{lemma}
\begin{proof}
Clear denominators simultaneously. On a fixed circle about the origin
containing all zeros of $V$ strictly inside, $|AV|>|U|$ for large $A$.
Rouch\'e's theorem gives the bounded roots. Complex conjugation fixes
the remaining root, and the sum of the roots gives the formula.

In a proper factorization over $\Q$, Gauss's lemma supplies a
nonconstant integer factor all of whose roots are in the fixed disc
and whose leading coefficient divides $\lc(U)$. Its coefficients are
bounded independently of $A$ by the elementary symmetric functions
of the roots. Only finitely many factors can occur. Any one occurring
at two parameters would divide both $U$ and $V$, which is impossible.
\end{proof}

\begin{proposition}\label{prop:interp}
Allow $\ell_i\ge1$ and $R\in\Q[T]$ of degree less than $L$.
For the congruence $g_\alpha\equiv R\pmod P$ with a real algebraic
integer of degree at least two, it is necessary that
\[
 R\in\Z[T],\qquad R(t_i)\ne0\quad(1\le i\le b).
\]
Under these conditions every degree $k>L$ occurs with arbitrarily
large positive $\alpha$. For $2\le k<L$ the only candidate is $R$,
and for $k=L\ge2$ it is $P+R$. In these last cases one tests the
candidate for degree, monicity, irreducibility and a real root.
\end{proposition}
\begin{proof}
Division by the monic polynomial $P$ gives an integral remainder.
Irreducibility in degree at least two excludes an integer root.
The claims for $k\le L$ follow by division. For $k>L$ take $W$ as
in \eqref{eq:family} and apply Lemma~\ref{lem:pencil} to
$U=TW+R$, $V=W$. They are coprime by the nonvanishing conditions.
The negative of the unbounded root is the desired $\alpha$.
\end{proof}

\begin{lemma}\label{lem:critical}
For the affine data in Theorem~\ref{th:paths}, the only possible
rational critical value of $g_A$ for all sufficiently large $A$ is
$m-HA$. Its fibre has an unramified point.
\end{lemma}
\begin{proof}
Write
\[
 g_A'=U+AV,\qquad U=W+TW'+H,\qquad V=W',\qquad C=\gcd(U,V).
\]
A root $\eta$ of $C$ satisfies $W'(\eta)=0$ and $W(\eta)=-H$,
so $g_A(\eta)=m-HA$. The same value occurs at $-A$ and
$g_A'(-A)=H+W(-A)\ne0$ for large $A$.

At the $b$ distinct roots of $W$ the derivative $W'$ has total
multiplicity $k-1-b$, and $C$ has none of these roots. Thus
$\deg C\le b-1$. The polynomials $U/C,V/C$ have degrees $d,d-1$
where $d\ge k-b\ge2$ since $k> L\ge2b$.
By Lemma~\ref{lem:pencil}, $(U+AV)/C$ is irreducible for large $A$.
One root equals $-(k-1)A/k+O(1)$, and at least one other root stays
bounded. At the first root $|g_A|$ has order $A^k$, since both
$T$ and $T+A$ have order $A$ there. At the bounded root it is $O(A)$.
If any of these conjugate critical points had a rational image,
all their images would agree. This proves the assertion.
\end{proof}

\section{Paths with prescribed endpoints}

\begin{proposition}\label{prop:path}
Let $g$ be a nonconstant complex polynomial with finite critical value
set $V$. Suppose $V\cap\Z$ is empty or consists of one point whose
fibre contains an unramified point. Then the assertion about path
classes in Theorem~\ref{th:paths} holds for $g$.
\end{proposition}
\begin{proof}
Set $Y=\Om\setminus V$. The restriction $g^{-1}(Y)\to Y$ is a finite
covering since $g$ is proper and unramified there. Its source is the
plane minus a locally finite set, hence path connected. For $b_0\in Y$
the permutation group $G$ of the covering acts transitively on the
fibre over $b_0$.

Let $H_0$ be the image in $G$ of the kernel of
$\pi_1(Y,b_0)\to\pi_1(\Om,b_0)$. It is normal in $G$. On its orbits
$G$ acts transitively, and all meridians about $V\setminus\Z$ act
trivially. Meridians about the regular integers act trivially even
on the fibre. The action on the orbit set therefore factors through
$\pi_1(\C\setminus(V\cap\Z),b_0)$. Indeed filling punctures kills
the normal subgroup generated by their meridians, as follows by
van Kampen in discs. Every loop and every homotopy has compact image,
so finite discs suffice here.

This last group is trivial or cyclic. In the cyclic case its generator
fixes an orbit, since a small loop at the exceptional integer fixes a
sheet coming from an unramified point. A transitive cyclic action with
a fixed point has just one point. Thus $H_0$ is transitive on the fibre.

Given endpoints in $Y$, perturb the path within its class to avoid $V$
and lift from the specified initial point. At the final endpoint append
a loop representing a kernel element that moves the terminal sheet to
the prescribed sheet. Its projection is null-homotopic in $\Om$.
For an endpoint in $V\setminus\Z$ use a short arc in the local inverse
branch at the chosen unramified preimage to move the endpoint into
$Y$, then undo this adjustment. This proves the relative statement,
including the assertion for loops.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:paths}]
Proposition~\ref{prop:interp} and its construction give the first
assertion. Apply Lemma~\ref{lem:critical} and
Proposition~\ref{prop:path} for the second. At $t_i$ the derivative is
$H\ne0$, so a small circle at $m+Ht_i$ has a single-valued inverse
branch there. A based meridian consists of an access path, the circle
and the reverse access path. Realize the access path class from the
same chosen base sheet to the point on this inverse branch and take
the inverse circle. This can be done for every marked point with
the same $g_A$ and base sheet.
\end{proof}

For a holomorphic system on $\Om$, transport in the pullback along
a source path equals transport along its image by the chain rule.
Homotopy invariance then gives precisely the prescribed matrices,
including their ordered products. When $H=1$, local coefficients
of a logarithmic system are preserved to a prescribed order as well.
With $v=g_A(t_i+u)-(m+t_i)=u+O(u^{\ell_i})$ one has
\[
 \frac{v'}{v}-\frac1u=\frac{\dd}{\dd u}\log(v/u)=O(u^{\ell_i-2}),
 \qquad B(v)v'-B(u)=O(u^{\ell_i-1})
\]
for holomorphic $B$. Thus a simple pole and regular terms through
degree $a$ agree if $\ell_i\ge a+3$.

\begin{example}\label{ex:seven}
Take $m=505681$, nodes $-12,0,12$, and $\ell_i=2$. Put
\[
 W(T)=T^2(T^2-144)^2,\qquad g(T)=m+T+(T+73)W(T).
\]
The values at $-73,-74$ are $505608,-155683401017$. The polynomials
$g,g'$ are irreducible modulo $17,5$, respectively, as certified in
Section~\ref{sec:cert}. Hence $g=g_\alpha$ for $73<\alpha<74$.
A rational critical value would be common to all six conjugate critical
points, giving six distinct multiple roots of a polynomial of degree
seven. Thus Proposition~\ref{prop:path} applies.

Degree seven is minimal even upon allowing real algebraic irrational
$\alpha$ with primitive minimal polynomial $F$ of positive leading
coefficient $a$, using the normalization $(-1)^k a F(-T)$ in degree $k$.
This has leading coefficient $a^2$ and a real root. Agreement with
$m+T$ in value and first derivative at all three nodes forces the
difference to be divisible by $W$. Below degree six this forces
identity. In degree six the polynomial must be $m+T+a^2W(T)$, which
is positive for $T\ge-m$ and also for $T<-m$ since $W(T)>|T|$ there.
\end{example}

\section{Divisor counts at polynomial values}

Sample $n$ uniformly from $1,\ldots,\lfloor X\rfloor$, put
$L_X=\log\log X$, and write $\omega$ for the number of distinct prime
divisors. We may omit the finitely many inputs at which any of the
fixed polynomials vanishes. The notation $O_{\Prob}(1)$ denotes a
family bounded in probability.

\begin{lemma}\label{lem:joint}
Let $F_1,\ldots,F_r$ be distinct nonconstant primitive irreducible
integer polynomials with positive leading coefficients. Then
\begin{equation}\label{eq:joint}
 \left(\frac{\omega(|F_\nu(n)|)-L_X}{\sqrt{L_X}}\right)_{\nu=1}^r
      \ \Longrightarrow\ (Z_\nu)_{\nu=1}^r ,
\end{equation}
where the $Z_\nu$ are independent standard normal variables.
For a finite collection of polynomials
$B=C_B\prod_{\nu=1}^r F_\nu^{a_\nu(B)}$ with $C_B\in\Z\setminus\{0\}$
and $a_\nu(B)$ nonnegative integers, we have jointly
\begin{equation}\label{eq:log}
 \lgt\tau(|B(n)|)
 =\sum_{\nu=1}^r c_\nu(B)\omega(|F_\nu(n)|)+O_{\Prob}(1),
 \qquad c_\nu(B)=\lgt(1+a_\nu(B)).
\end{equation}
\end{lemma}
\begin{proof}
Exclude primes dividing the constants, leading coefficients,
discriminants and pairwise resultants. At each remaining prime $p$
the root sets are disjoint and simple. Write $\rho_\nu(p)$ for
their sizes. With sums restricted to good primes we have
\begin{equation}\label{eq:mertens}
 \sum_{p\le y}\frac{\rho_\nu(p)}{p}=\log\log y+O(1).
\end{equation}
Indeed, if $\theta$ is a root of $F_\nu$ and $a=\lc(F_\nu)$ then
$a\theta$ is integral and generates the same field. Omit also the
primes dividing the index of $\Z[a\theta]$ in its ring of integers.
The Dedekind--Kummer theorem identifies the linear factors of the
minimal polynomial of $a\theta$ modulo $p$ with the prime ideals
of norm $p$. Scaling by $a$ preserves the root count there.
Prime ideals of higher residue degree contribute $O(\sum_p p^{-2})$
to the sum of reciprocal norms. This yields \eqref{eq:mertens} by
the number field Mertens theorem \cite[Theorem~1, (B1)]{GL}.

For completeness, take $y=X^{L_X^{-1/4}}$ and choose independent
uniform residues $U_p$ modulo each good $p\le y$. Fix a nonzero real
vector $u=(u_\nu)$, and set
\[
 \xi_p=\sum_{\nu}u_\nu
  \left(\mathbf{1}_{p\mid F_\nu(U_p)}-\rho_\nu(p)/p\right).
\]
The sum $V$ of their variances equals
\[
 \sum_{p\le y}\left\{\sum_\nu u_\nu^2\frac{\rho_\nu(p)}p
      -\left(\sum_\nu u_\nu\frac{\rho_\nu(p)}p\right)^2\right\}
 =\|u\|^2\log\log y+O(1).
\]
For every fixed $q\ge1$ the $q$th moment of
$V^{-1/2}\sum_{p\le y}\xi_p$ tends to the corresponding Gaussian
moment. Indeed, a prime occurring once contributes zero. Each block
of $j\ge2$ equal primes contributes at most
$\sum_p\mathbb E|\xi_p|^j=O_j(V)$ by uniform boundedness. Only
pairings survive after normalization. Each pairing contributes
$1+o(1)$, since imposing distinct primes on its pairs changes the
unnormalized sum by $O_q(V^{q/2-1})$.

Replacing every $U_p$ by the same integer $n$, each term of the
expanded moment before normalization is bounded and periodic of
period at most $y^q$. Its complete-period average equals the model
expectation by the Chinese remainder theorem. Over the full sample
the total error is $O_q(y^{2q}/X)=o(1)$. Thus the moment criterion
for the normal law applies. We can now omit the exceptional inputs.
Since $\log\log y=L_X-\frac14\log L_X$ and each nonzero value
$F_\nu(n)$ has $O(L_X^{1/4})$ prime factors exceeding $y$, the same
limit holds for the full counts after the stated centering and scaling.
The Cram\'er--Wold criterion gives \eqref{eq:joint}.

For \eqref{eq:log}, a good prime dividing $F_\nu(n)$ to exponent $e$
contributes an error at most $O(e-1)$ since it divides no other factor.
Every root lifts uniquely to each prime power by simplicity.
Polynomial growth therefore bounds the expected total absolute error
for good primes up to $\sqrt X$ by a constant times
\[
 \sum_{p\le\sqrt X}
 \sum_{2\le j\le C\log X/\log p}(p^{-j}+X^{-1})=O(1)
\]
for some fixed $C$. Larger primes have bounded total multiplicity.

For a fixed excluded prime $p$ and $F=F_\nu$ of degree $d$, write
$b=v_p(\lc(F))$. For $j>b$ put $w=\lceil(j-b)/d\rceil$.
The solutions of $p^j\mid F(n)$ occupy at most $d$ classes modulo
$p^w$. Otherwise choose representatives $n_0,\ldots,n_d$ of $d+1$
different classes and use
\[
 \lc(F)=\sum_{i=0}^d\frac{F(n_i)}{\prod_{l\ne i}(n_i-n_l)}.
\]
Each summand would have valuation at least $j-d(w-1)>b$.
Thus the probability of divisibility is $O_d(p^{-w}+X^{-1})$.
Summing up to $j=O(\log X)$ bounds the expected valuations on
nonzero values. The excluded primes contribute bounded expected
absolute error as well. Markov's inequality and finiteness of the
collection prove \eqref{eq:log}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:density}]
Factor all the polynomials in $n$ simultaneously as in
Lemma~\ref{lem:joint}. Put $D(B)=\sum_\nu c_\nu(B)$. In particular
$D(Q_j)=1$. If $D(B)>1$, then
\[
 \frac{1}{L_X}\lgt\frac{\tau(B)}{\tau(Q_j)}
      \ \longrightarrow\ D(B)-1>0
 \quad\text{in probability}.
\]
If $D(B)=1$, there is exactly one nonconstant irreducible factor,
of multiplicity one. It differs from the primitive factor of $Q_j$.
Indeed, if the polynomials were proportional, undoing the substitution
$T=Mn$ would give
\[
 g_i(T)+j=c(m+T+j)\quad\text{or}\quad g_i(T+j)=c(m+T+j).
\]
Evaluation at $0$ in the first identity or at $-j$ in the second
gives $c=1$, contrary to assumption. Thus in this case
\[
 \frac{1}{\sqrt{L_X}}\lgt\frac{\tau(B)}{\tau(Q_j)}
     \ \Longrightarrow\ \mathcal N(0,2).
\]
The limiting law has no atom at zero. In both cases the absolute
logarithm to base two exceeds one with probability tending to one.
It follows that $|\tau(B)-\tau(Q_j)|\ge\tau(Q_j)/2$ with the same
asymptotic probability. Since $\lgt\tau(Q_j)/L_X$ tends to one in
probability, this lower bound exceeds $(\log X)^{\log 2-\eps}$ with
probability tending to one. Subtracting two from each count preserves
the difference. Taking the finite intersection proves \eqref{eq:diff}.
\end{proof}

\subsection{The critical scale}
Write $\Phi$ for the standard normal distribution function and put
\[
 H_X(x)=2^{L_X+x\sqrt{L_X}},\qquad
 S_X(w)=\frac{\lgt\max\{1,|w|\}-L_X}{\sqrt{L_X}}.
\]
In particular $H_X(0)=(\log X)^{\log 2}$. A difference of divisor
counts at this scale is governed by the larger of two fluctuations.
We state the joint form to keep track of shared terms.

\begin{theorem}\label{th:critical}
Let $F_1,\ldots,F_r$ be as in Lemma~\ref{lem:joint}, let $b_\nu$
be fixed positive integers and put $T_\nu=\beta(b_\nu|F_\nu(n)|)$,
omitting the finitely many indices with an argument below two.
For any fixed finite collection of nonzero vectors $a\in\mathbb R^r$,
jointly over the collection,
\[
 S_X\left(\sum_\nu a_\nu T_\nu\right)
   \ \Longrightarrow\ \max_{\nu:\,a_\nu\ne0} Z_\nu ,
\]
with the same independent standard normals as in \eqref{eq:joint}.
In particular, for any single comparison in \eqref{eq:diff} with
$D(B)=1$,
\[
 \Prob\{|\beta(B)-\beta(Q_j)|>H_X(x)\}\longrightarrow 1-\Phi(x)^2 .
\]
For $D(B)>1$ this probability tends to one for every fixed real $x$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:joint}, $S_X(T_\nu)$ converge jointly to the
$Z_\nu$. Indeed each divisor count tends to infinity in probability,
so subtracting two changes its logarithm by a quantity tending to
zero in probability outside an event of vanishing probability.
For any two different indices, the absolute difference of the
unscaled logarithms tends to infinity in probability. To see this,
divide by $\sqrt{L_X}$ and use the absence of an atom at zero in
the limiting absolute normal difference. Fixed nonzero coefficients
add only bounded constants to these logarithms.

Thus, on the support of each vector, the largest absolute summand
dominates the sum of the remaining absolute values by a factor
tending to infinity in probability, with the singleton case immediate.
The ratio of the absolute value of the sum to the largest absolute
summand tends to one in probability. We take the ratio on the event
that the denominator is positive, whose probability tends to one. These statements hold simultaneously by finiteness.
Taking logarithms and applying the continuous mapping theorem proves
the joint assertion. For $D(B)=1$ the two primitive factors are
distinct by the proof of Theorem~\ref{th:density}, giving the stated
maximum of two normals. For $D(B)>1$ the same proof gives
$\tau(Q_j)/\tau(B)\to0$ and $\lgt\tau(B)/L_X\to D(B)$ in probability,
which proves the last assertion.
\end{proof}

Hence the exponent $\log 2$ in Theorem~\ref{th:density} is sharp
whenever at least one comparison has $D(B)=1$. At this exponent a
single such gap exceeds the threshold with limiting probability $3/4$.
For every larger exponent that probability tends to zero by tightness
of the normalized logarithm.

\section{Monodromy and joint orders}\label{sec:orders}

Fix an integer $h\ge1$ and $m>h+1$. Extend $\beta$ evenly to $\Z$,
with $\beta(0)=\beta(1)=0$. Put
\[
 \mathcal B(z)=\sum_{l\ge2}\beta(l)
  \left(\frac1{z-l}+\frac1{z+l}\right),\qquad
 A_M(z)=\frac{\pi}{M}\cot\frac{\pi(z-1)}{M}.
\]
The paired series converges normally off its possible poles, since
$\sum_{l\ge2}\beta(l)l^{-2}=(\zeta(2)-1)^2$. Consider the system
on $\Om$
\begin{equation}\label{eq:system}
 2\pi\ii\,Y'=
 \begin{pmatrix}
 0&A_M(z)&0\\
 0&-\mathcal B(z-h)&\mathcal B(z)\\
 0&0&-\mathcal B(z-h)-\mathcal B(z+h)
 \end{pmatrix}Y .
\end{equation}
For a positive meridian at an integer $N$, write
$a=\beta(N-h)$ and $c=\beta(N+h)$. The eigenvalues of the
monodromy in decreasing order, with ties allowed, are
\[
 1,\qquad \lambda_2(N)=\e^{-a},\qquad
 \lambda_3(N)=\e^{-a-c}.
\]
Indeed, the diagonal entries of the triangular transport solve scalar
equations, so their multipliers follow by integration. The access
path only conjugates the matrix.

At $t=Mn$ compare the pullback by $T\mapsto m+T$ with the pullbacks
by the $g_i$ in Theorem~\ref{th:density}. Each derivative is eventually
positive, so a small positive circle at $t$ winds once about the
corresponding image in each case. Applying \eqref{eq:diff} at
$j=-h$ gives simultaneously
\[
 \big|\log\lambda_2(g_i(t))-\log\lambda_2(m+t)\big|
       >(\log X)^{\log 2-\eps}
\]
on a proportion tending to one of the indices. Both centres are
congruent to $m$ modulo $M$. This comparison uses $g_i(t)-h$.
The quantity $g_i(t-h)$ instead records the image of a different
source puncture.

\begin{theorem}\label{th:ranks}
Take $H=1$ in Theorem~\ref{th:paths}, include $0$ among the nodes,
and suppose $m+t_i+j\ne0$ for each node and $j\in\{-h,0,h\}$.
Fix $s\ge1$. Choose positive integers
$A_1,\ldots,A_s$, each sufficiently large, at pairwise distances
greater than $2hk$, and
put $g_i=g_{A_i}$. Then the natural density of indices $n$ for which
every new $\beta$ in \eqref{eq:diff} exceeds its old counterpart,
for all three shifts and both orders of evaluation, is
\[
 \frac1{(2s+1)^2(s+1)}.
\]
For the output shifts $P_{ij}$ alone it is $1/(s+1)^3$.

In \eqref{eq:system} the density that all $s$ new values are strictly
smaller than the old value is $1/(s+1)$ for either eigenvalue
$\lambda_2$ or $\lambda_3$ taken separately. The densities that
both eigenvalues are strictly smaller for every map, or strictly
larger for every map, respectively, are
\begin{align}
 d_-&=\frac1{(s+1)(s+2)}
       +\frac1{s+1}\left(\int_0^1(1-v^2)^s\,\dd v-\frac1{2s+2}\right),
       \label{eq:smaller}\\
 d_+&=\frac{s+2}{2(s+1)^2}.\label{eq:larger}
\end{align}
\end{theorem}

\begin{proof}
For each $j$, Lemma~\ref{lem:pencil} applied with $U=TW+m+T+j$
and $V=W$ gives irreducibility of $g_i(T)+j$. Translation preserves
irreducibility of $g_i(T+j)$. To distinguish these monic polynomials,
the coefficient of $T^{k-1}$ in $g_i(T+u)+v$ is
\[
 A_i+[T^{k-2}]W+ku .
\]
The separation of the parameters determines $i$ and the input shift
$u$, after which the constant term determines the output shift $v$.
Thus only the two evaluations at $j=0$ coincide for each map.
The three old polynomials are distinct and linear. Substitution of
$Mn$ for $T$ preserves irreducibility and distinctness up to scalars
over $\Q$.

By Lemma~\ref{lem:joint} the centred logarithms to base two of the
divisor counts, divided by $\sqrt{L_X}$, have independent standard
normal limits for the distinct polynomials. Ties have limiting
probability zero, so each ordering is equally likely in the limit.
The disjoint groups at shifts $-h,0,h$ have sizes $2s+1,s+1,2s+1$.
The old value must be the smallest in each group. Restricting to
output shifts gives three groups of size $s+1$. This proves the
first two assertions.

For each centre the second and third eigenvalues decrease with
$a$ and $a+c$, respectively. The inequalities
\[
 0\le \lgt(a+c+4)-\max\{\lgt(a+2),\lgt(c+2)\}\le1
\]
show that the limiting ranks are determined by the first normal
coordinate and the maximum of the two coordinates for that centre.
Between centres both comparisons have null tie sets. Exchangeability
gives the separate densities.

Applying the standard normal distribution function preserves all
orders and gives independent uniform coordinates on $[0,1]$. Write
$u,v$ for the old pair and $x,y$ for a new pair. Both eigenvalues
decrease precisely in the limiting event
$x>u$, $\max(x,y)>\max(u,v)$. Its conditional probability given $u,v$
and that of the reverse event are
\[
 p(u,v)=
 \begin{cases}1-u&v\le u,\\(1-v)(1+v-u)&v>u,\end{cases}
 \qquad q(u,v)=u\max(u,v).
\]
Indeed, when $v>u$ the first event excludes the rectangle
$u<x\le v$, $y\le v$ from $x>u$. Conditional independence gives
the integrals of $p^s$ and $q^s$ over the unit square.
For $p^s$ the lower triangle contributes $\int_0^1u(1-u)^s\,\dd u$.
Integration in $u$ on the upper triangle gives
$((1-v^2)^s-(1-v)^s)/(s+1)$. These yield \eqref{eq:smaller}.
The two triangles for $q^s$ contribute $1/(2s+2)$ and
$1/((s+1)(2s+2))$, giving \eqref{eq:larger}.
\end{proof}

\subsection{Simultaneous gaps for the pullbacks}
For $\ell=2,3$ put
\[
 G_{\ell i}=\big|\log\lambda_\ell(g_i(t))-\log\lambda_\ell(m+t)\big|.
\]
These are logarithmic gaps. The eigenvalues themselves tend to zero
in probability by Lemma~\ref{lem:joint}, so their absolute differences
also tend to zero.

\begin{corollary}\label{cor:simultaneous}
Under the assumptions of Theorem~\ref{th:ranks}, fix $x\in\mathbb R$,
write $p=\Phi(x)$ and define $R_d(u)=1-u+u(1-u)^d$.
The probability that all absolute gaps in \eqref{eq:diff} for
$j=-h,0,h$ and both orders exceed $H_X(x)$ tends to
\[
 R_{2s}(p)^2 R_s(p).
\]
For output shifts alone the limit is $R_s(p)^3$. Moreover,
\[
 \Prob\{\min_i G_{2i}>H_X(x)\}\to R_s(p),\qquad
 \Prob\{\min_i G_{3i}>H_X(x)\}\to R_s(p^2).
\]
Requiring both families of logarithmic gaps to exceed the same
threshold gives the first limit $R_s(p)$.
\end{corollary}
\begin{proof}
The distinct primitive factors in Theorem~\ref{th:ranks} give
independent normal coordinates. By Theorem~\ref{th:critical}, a
comparison crosses the threshold in the limit precisely when at
least one of its coordinates exceeds $x$, up to a null boundary.
For one old coordinate and $d$ new ones, all comparisons cross
if the old coordinate exceeds $x$, or if it does not and every
new one does. These disjoint cases give $R_d(p)$. The three groups
are independent in the limit and have $2s,s,2s$ new coordinates,
respectively, or $s$ each for output shifts alone.

For $\lambda_2$ use the output group at $-h$. For $\lambda_3$ each
difference involves four distinct terms with coefficients $\pm1$.
Group the two coordinates at each centre by their maximum. This
maximum has distribution function $\Phi^2$, giving $R_s(p^2)$.
Each of these four-term maxima includes both coordinates used for
the corresponding two-term maximum, proving the final assertion.
\end{proof}

For one map and $x=0$ the two spectral probabilities are $3/4$ and
$15/16$. For the four maps below they are $17/32$ and $849/1024$.
The common old centre accounts for the dependence between maps.

\subsection{Finite certificates}\label{sec:cert}
Take $M=840$, $h=12$ and the nodes, $m$ and $W$ of
Example~\ref{ex:seven}. Here $m=1+602M=11\cdot45971$ and trial
division through the square roots verifies primality of $45971$
and $m\pm12$. Four polynomials $g_A=m+T+(T+A)W$ share the three
prescribed values and first derivatives. The entries below are primes
certifying irreducibility of the indicated polynomials.
\[
\begin{array}{r|rrrr}
 A&g_A-12&g_A&g_A+12&g_A'\\ \hline
 73&5&17&7&5\\
 242&2&2&2&5\\
 411&5&37&59&19\\
 580&2&2&2&5
\end{array}
\]
For each entry $p$, reduction preserves degree. For the corresponding
monic reduction $F$ one obtains
$\gcd(F,T^{p^j}-T)=1$ for $j=1,2,3$, by successively taking $p$th
powers modulo $F$ starting with $T$. This excludes every factor of
degree at most three, sufficient in degrees six and seven.
Moreover $g_A(-A)>0>g_A(-A-1)$ in each row. The argument of
Example~\ref{ex:seven} thus gives the path assertion in every case.

The parameter spacing is $169>2hk=168$, so the proof of
Theorem~\ref{th:ranks} applies directly. There are $9+5+9=23$
distinct polynomials. The two divisor comparison densities are
$1/405$ and $1/125$. The integral in \eqref{eq:smaller} equals
$128/315$ for $s=4$, giving $d_-=149/1575$ and $d_+=3/25$.
Equivalently, enumerating the $10!$ rankings of the ten endpoint
coordinates gives $343296$ and $435456$ favourable permutations,
respectively.

\paragraph{A change in the direction of comparison.}
To see the effect of the order of evaluation at a single input, take
the polynomial $g=g_{73}$ from Example~\ref{ex:seven} and set $t=1$
here, independently of the progression with $M=840$ above. Although
$g$ and $m+T$ agree in value and first derivative at $-12,0,12$,
we have $m+1=505682$ and $g(1)=2018908$. Direct divisor counts give
\[
\begin{array}{r|rrr}
 j&\tau(m+1+j)&\tau(g(1)+j)&\tau(g(1+j))\\ \hline
 -12&16&20&24\\
 0&16&6&6\\
 12&16&32&12
\end{array}
\]
At $j=12$ the output shift doubles the reference count, whereas the
input shift reduces it by a quarter. Subtracting two from every entry
preserves the direction of each comparison.

\section{A single shift with bounded original divisor count}

The density result allows the original divisor counts to grow. For a
fixed shift one can keep the original count constant and force all
the new counts to be large along an infinite subsequence.

\begin{proposition}
Under the assumptions of Theorem~\ref{th:density} fix $j\in\JR$
and put $N=m+j$, $c=\gcd(M,N)$. For every positive integer $b$
there exist infinitely many $n$ such that
\[
 \tau(Q_j)=2\tau(c),\qquad
 \min_{1\le i\le s}\{\tau(P_{ij}),\tau(\widetilde P_{ij})\}
       \ge 2^b.
\]
\end{proposition}
\begin{proof}
Work in the variable $T$ before substituting $Mn$. From each of
$g_i(T)+j$ and $g_i(T+j)$ remove the largest power of $T+N$,
leaving $V(T)\in\Z[T]$ with $V(-N)\ne0$. The quotient is nonconstant.
Indeed, an identity with $a(T+N)^d$, for positive integers $a,d$,
would give $N=aN^d$ by evaluation at $0$ for an output shift or
$m=am^d$ by evaluation at $-j$ for an input shift. Either forces
$a=d=1$ and $g_i(T)=m+T$.

For each quotient choose $b$ primes at which it has a root, avoiding
divisors of $MV(-N)$ and all previously chosen primes. Such primes
exist by the elementary argument of Schur. Given any finite list of
primes with product $D$, take $v=V(x_0)\ne0$ for an integer $x_0$.
Then $V(x_0+vDz)/v$ is a nonconstant integer polynomial in $z$
congruent to one modulo $D$. A value of absolute size greater than
one supplies a prime outside the list.

For each selected prime $\ell$ prescribe $Mn$ to equal a root of
the corresponding $V$ modulo $\ell$. This ensures
$\ell\nmid Mn+N$. The Chinese remainder theorem gives a progression
$n=n_0+Rz$ with $R$ the product of the selected primes. On it,
\[
 \frac{Mn+N}{c}=\frac{Mn_0+N}{c}+\frac Mc Rz
\]
has coprime constant and linear coefficients, by the choice of
residues and $\gcd(M/c,N/c)=1$. Dirichlet's theorem on primes in
arithmetic progressions gives infinitely many positive $z$ for
which this is a prime not dividing $c$. For large such $z$ all
the new values are positive and each is divisible by its $b$
assigned primes, as required.
\end{proof}

\paragraph{Finite checks.}
The program \texttt{anc/check.py} checks the polynomial certificates and
enumerates the endpoint rankings in Section~\ref{sec:cert}.
The program \texttt{anc/check\_gaps.py} enumerates the threshold events
of Corollary~\ref{cor:simultaneous} in the limiting model for five
values each of $s$ and $p$ and checks the table at $t=1$. Both outputs are in \texttt{anc/}.
The limiting assertions follow from the proofs above.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on arithmetic pullbacks and divisor counts as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included deriving the critical threshold laws for divisor counts and logarithmic spectral gaps. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}